\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{needspace}
\usepackage{amsmath,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.5cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{17,67,122}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hyperfootnotes=false,linktoc=all,
pdftitle={Mixing times for adjacent rotations on compact matrix groups}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\res}{\mathcal R}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\graph}{\mathcal G}
\newcommand{\dir}{\mathcal E}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]\emergencystretch=1em
\hypersetup{pdftitle={Mixing times for adjacent rotations on compact matrix groups},pdfauthor={Ziming Wang}}
\title{Mixing times for adjacent rotations\\on compact matrix groups}
\makeatletter
\renewcommand{\@maketitle}{%
\begin{center}
\begin{minipage}{14cm}\centering
{\Large\bfseries\@title\par}
\end{minipage}\par
\medskip
{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}}
\makeatother
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
On a cycle with $n$ vertices, left multiplication by a Haar $\mathrm{U}(2)$ matrix on
a uniformly chosen edge mixes in order $n^3\log(n/\epsilon)$ steps for
$0<\epsilon\le1/4$. This determines the mixing time up to constants in the first version of
Bourgain's question \cite[after (1.3)]{B1} for total variation and for $W_1,W_2$ with the
unnormalized Hilbert--Schmidt distance. The same estimates hold on paths and
for $\mathrm{SU}(n)$ and $\mathrm{SO}(n)$. Alternating the two matchings
of a path or an even cycle takes order $n^2\log(n/\epsilon)$ periods.
For the second version \cite{B2}, with a fixed densely generating probability
on $\mathrm{SU}(2)$, we obtain matching bounds on the cycle when some
convolution power has a nonzero absolutely continuous component.

\end{abstract}
\begingroup
\fontsize{9pt}{10.4pt}\selectfont
\makeatletter
\renewcommand*\l@section[2]{\vskip .23em\relax
\@dottedtocline{1}{0em}{1.5em}{\bfseries #1}{\bfseries #2}}
\makeatother
\tableofcontents
\endgroup
\section{Introduction}
\subsection{Background and motivation}

Write $G_n$ for one of $\U(n),\SU(n),\SO(n)$, with Haar probability $m_n$.
An update on an edge $e=\{i,j\}$ multiplies the current matrix on the
left by an independent copy of an element of $G_2$, acting in the indicated
two coordinates. Unless stated otherwise the local law is Haar.

A single column already shows why adjacency matters. Its squared moduli sum to
one, and an update moves mass between just two neighboring sites. Starting with
all the mass at one vertex, it takes many steps to spread it around the cycle.
Even after each column has spread out, closeness of the joint matrix law to
Haar measure requires an estimate on all the columns together.

Bourgain's first formulation \cite[p.~2, (1.3)]{B1} takes $G_n=\U(n)$ and chooses
one of the $n$ cycle edges uniformly and independently at each step. The local law
is Haar measure on $\U(2)$. Following (1.3) he asks how the approximation time
depends on $n$ and the error $\epsilon$, and Proposition~2 gives a polynomial
bound. We specify the distances below, since the dependence on $n$ changes even
under a rescaling of the ground metric.

In the second version \cite[p.~2, (1.3)]{B2} the group is $\SU(n)$ and the fixed
local probability on $\SU(2)$ need only have support generating a dense subgroup.
See also the published chapter \cite{B3}. This change matters for total variation.
With a finitely supported law the walk from a point is supported on a finite set
at each finite time, and Haar measure gives that set mass zero. Wasserstein
distance still allows convergence in this case. In both versions Section~5
also considers a different experiment in which the updates are first fixed and
one then randomizes their signs. Throughout this paper we sample the updates
independently and study the resulting law.

For a transition kernel $P$ and a distance $D$ on probability measures set
$$
t_D(\epsilon)=\min\{t\ge0:\ \sup_x D(P^t(x,\cdot),m_n)\le\epsilon\},
$$
with value infinity when the set is empty. We use total variation
$\|\mu-\nu\|_{\TV}=\sup_A|\mu(A)-\nu(A)|$ and the Wasserstein distances
$W_1,W_2$ for $\|x-y\|_F=(\Tr((x-y)^*(x-y)))^{1/2}$.
Write $\overline W_p=W_p/\sqrt n$. All our kernels preserve Haar measure.
Allowing arbitrary initial laws gives the same mixing times, by convexity of
total variation and of the $p$th power of $W_p$.

Diaconis and Saloff-Coste \cite[Section~3D, Variation~2]{DStr}
obtained a spectral gap lower bound of order $n^{-3}$ for the adjacent
path walk on $\SO(n)$, see also \cite{DS}. A gap estimate alone does
not give the bounds here from a point mass. On the complex path, the
squared moduli in one column evolve by uniform redistribution of the
mass of an adjacent pair. The continuous-time cutoff of Caputo,
Labb\'e and Lacoin \cite{CLL} for this simplex walk already implies
the order $n^3\log n$ lower bound at fixed small total variation
error for the matrix walk. Indeed the total rate is $n-1$, the number
of steps is Poisson and every initial column distribution of masses
is realizable. We give one lower bound argument covering the three
groups, the cycle and the parallel updates.

Oliveira \cite{Oli} used local couplings on compact groups for the
complete-graph Kac walk. For total variation on $\SO(n)$, Pillai and Smith
\cite{PS,PS26} studied the endpoint as a function of the rotations.
Jiang \cite[Theorem~1.1]{Jiang} gives a quadratic mixing bound at fixed
accuracy on the complete graph. Our general graph bound below incurs an
additional logarithm on that example. Sepehri \cite{Sep} studies a sampler
using systematic sweeps, with additional permutation and transform steps.
Alon and Puder \cite{AP} study spectral gaps for random walks generated by
unitary blocks on hypergraphs.
For parallel random perfect matchings see Chen et al.~\cite{Chen}.
Our fixed alternating matchings are the one-dimensional geometry studied
by Shou et al.~\cite{Shou}. On the even path with independent endpoint phases and two layers
per period, their Theorem~4.5(ii) and Remark~4.1(1) give a $W_2$ upper bound
$O(n^3\log^2 n\log(n/\epsilon))$ in periods and ask about its sharpness.
Their depth unit consists of two layers, and the distance in their
formula (4.14) uses the unnormalized Hilbert--Schmidt norm.
Theorem~\ref{thm:main}(ii) determines the order in exactly those units.

\subsection{Main results}

In each walk the time variable counts applications of the indicated kernel.
For alternating matchings one application consists of both layers.

\begin{theorem}\label{thm:main}
Let $n\ge8$. In each of the three groups the following estimates hold
with absolute constants. Take $0<\epsilon\le1/4$ for
$D\in\{\TV,W_1,W_2\}$ and $0<\epsilon\le1/8$ for $\overline W_p$,
$p=1,2$.
\begin{enumerate}
\item On the path or cycle, with one uniform edge per step,
$$
t_D(\epsilon)\sim n^3\log(n/\epsilon),\quad
t_{\overline W_p}(\epsilon)\sim n^3\log(1/\epsilon).
$$
\item On the path or an even cycle, take two layers per period.
Update $(1,2),(3,4),\ldots$ in the first layer and
$(2,3),(4,5),\ldots$ in the second, including $(n,1)$ in the second
layer on the cycle. All updates are independent. Counting periods,
$$
t_D(\epsilon)\sim n^2\log(n/\epsilon),\quad
t_{\overline W_p}(\epsilon)\sim n^2\log(1/\epsilon).
$$
For $\U(n)$ the same bounds hold if each idle endpoint receives an
independent Haar phase.
\end{enumerate}
\end{theorem}

For a connected graph on $n$ vertices let $w_e$ be positive edge
probabilities, used independently at each step. Let $\res$ be the maximum
effective resistance with these probabilities as conductances.

\begin{theorem}\label{thm:graph}
For $n\ge8$, $D=\TV,W_1,W_2$ and $0<\epsilon\le1/4$,
$$
t_D(\epsilon)\ll n\res\log(n/\epsilon).
$$
Over connected simple graphs with uniform edge probabilities, the largest
$t_D(\epsilon)$ has order $n^4\log(n/\epsilon)$.
\end{theorem}

For the next theorem take $G_n=\SU(n)$ and choose one cycle edge
independently and uniformly at each step. Orient the cycle as
$(1,2),\ldots,(n-1,n),(n,1)$ and use a fixed law $\eta$ on $\SU(2)$
in this order on the chosen edge. Let
$Tf(x)=\E f(gx)$ be the one-step average. Say that $\eta$ is spread out
if some convolution power has a nonzero absolutely continuous part.

\begin{theorem}\label{thm:gates}
Suppose the support of $\eta$ generates a dense subgroup of $\SU(2)$.
For $n$ sufficiently large in terms of $\eta$ and $0<\epsilon\le1/4$,
\begin{enumerate}
\item For $D=\TV,W_1,W_2$, $t_D(\epsilon)\gg_\eta n^3\log(n/\epsilon)$.
If $\eta$ is spread out, the matching upper bound holds.
\item For arbitrary such $\eta$,
$t_{W_2}(\epsilon)\ll_\eta n^4\log^4(n/\epsilon)$.
Moreover, if $\int u\,dm_n=0$, $\|u\|_2=1$ and $u$ has Lipschitz
constant $B$ for the Hilbert--Schmidt Riemannian distance, then
\begin{equation}\label{eq:restricted}
\|Tu\|_2\le1-c_\eta n^{-3}\log^{-2}(2+nB).
\end{equation}
The power three in this last estimate cannot be decreased even with
a fixed power of logarithmic loss.
\end{enumerate}
\end{theorem}

Without a spread-out assumption the general upper and lower bounds for $W_2$
in Theorem~\ref{thm:gates} leave a gap.
For a finitely supported local law the total variation time is infinite
for every $\epsilon<1$, even when its support generates a dense subgroup.

For Haar updates we can couple two walks by a small correction at every step.
The energy in the off-diagonal
part of a tangent vector then follows two particles killed when they
are updated together. The particle interpretation is related to the
meeting-time argument of \cite{Shou}. A deterministic inequality
turns contraction of the product of the corrected differentials into a
lower bound for the covariance of the endpoint map. We then use
cutoff integration by parts, as in \cite[Lemma~10.1]{Jiang}. On a weighted
graph we thin only the set of corrections, keeping the law of the walk
unchanged. For general local laws the proof also uses a low-frequency
eigenvector of a nonselfadjoint operator, entropy subadditivity
\cite{BCEM} and a theorem of Varj\'u \cite{Var} on a fixed product group.

\subsection{Organization}

Section~\ref{sec:tangent} bounds the survival time of the two particles and
derives the Wasserstein upper estimates. Section~\ref{sec:tv} proves a
smoothing estimate for the endpoint law and obtains total variation bounds.
Section~\ref{sec:lower} constructs diagonal statistics for the lower bounds.
Sections~\ref{sec:spread} and~\ref{sec:entropy} treat fixed local laws on
$\SU(2)$, first with a spread-out assumption for the upper bound and then
under dense generation alone.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item We write $a\ll b$ if $|a|\le Cb$ and $a\sim b$ for two-sided
comparison of nonnegative quantities. All logarithms are natural.
Constants are absolute unless a dependence is indicated.
\item For matrices in the group we use $\|\cdot\|_F$ for the Frobenius norm.
For linear maps on its Lie algebra we write $\|\cdot\|_{\op}$ for the operator
norm and $\|\cdot\|_{\HS}$ for the Hilbert--Schmidt norm. The action
$\Ad(g)X=gXg^{-1}$ preserves the Lie algebra inner product.
\item We use counting measure on the vertices of a graph. In estimates for a
single random edge, $t$ counts steps. In estimates for two alternating layers,
$t$ counts complete periods unless otherwise stated.
\end{itemize}

\section{Tangent vectors and two particles}\label{sec:tangent}

\subsection{A coupling along a path}

Write $V$ for the real Lie algebra of $G_n$ with the Hilbert--Schmidt
inner product $\Rea\Tr(X^*Y)$. Use the induced bi-invariant Riemannian
distance $d_G$. It dominates the chord distance and has diameter at
most $3\pi\sqrt n$. Indeed use the eigenangles in $[-\pi,\pi]$,
in conjugate pairs in the real case. For $\SU(n)$, if the angles
sum to $2\pi k$, adjust $|k|$ of them by $-2\pi\operatorname{sgn}k$.

Consider a finite schedule of $M$ updates. We may condition on the
schedule and on certain unmarked group elements. The other updates,
called marked, are conditionally independent Haar elements of their
specified subgroups. Let $P_j$ be the orthogonal projection in $V$
onto the Lie algebra of the $j$th subgroup for a marked update and
zero otherwise. Define
\begin{equation}\label{eq:cprod}
B_j=\Ad(g_j)(I-P_j),\quad C_j=B_j\cdots B_1,\quad C_0=I.
\end{equation}

\begin{lemma}\label{lem:couple}
Suppose $\E\|C_M v\|^2\le b\|v\|^2$ for all $v\in V$, with the
expectation over all randomness. Then the laws of $g_M\cdots g_1 x$
and $g_M\cdots g_1 y$ have a coupling with mean squared Riemannian
distance at most $b\,d_G(x,y)^2$.
\end{lemma}

\begin{proof}
Let $x_0(s)$, $0\le s\le1$, be a constant speed minimizing geodesic
from $x$ to $y$. Inductively write $X_j=\dot x_j x_j^{-1}$ and solve
$$
g_j^{-1}\dot g_j=-P_jX_{j-1},\quad x_j=g_jx_{j-1},
$$
with independent Haar starting values for the marked updates.
An unmarked element remains fixed. Conditional on the preceding paths
and the data of the schedule, each marked $g_j(s)$ is its initial
Haar element times a fixed element of its subgroup. Thus for every
fixed $s$ the joint law agrees with the given law. The differential
equation has a smooth solution on the whole interval by compactness.
In right-trivialized coordinates the product rule gives
$$
X_j=\dot g_j g_j^{-1}+\Ad(g_j)X_{j-1}
=\Ad(g_j)(I-P_j)X_{j-1}=B_jX_{j-1}.
$$
The dependence of $g_j(s)$ on the preceding paths therefore introduces
no extra derivative in the estimate of the speed. Consequently
$$
\E d_G(x_M(0),x_M(1))^2
\le\int_0^1\E\|C_M(s)X_0(s)\|^2\,ds\le b\,d_G(x,y)^2 .
$$
\end{proof}

In particular the Riemannian $W_2$ distance to Haar is at most
$3\pi\sqrt{nb}$ by averaging over $y$. Equivalently one may first
approximate Haar by finite measures and use continuity on the compact
group. All our kernels contract Wasserstein distance weakly by using
the same updates on both copies.

\subsection{Off-diagonal energy}

First mark every update. On edge $\{i,j\}$ the projection removes
the entire two by two block for $\U(n)$ and $\SO(n)$, and leaves only
its scalar part for $\SU(n)$. For $k\notin\{i,j\}$ the two entries
$X_{ik},X_{jk}$ are rotated by the same Haar matrix. The conditional
expectation of each squared modulus is half the sum of the two squares.
This follows from invariance under a signed swap and preservation of
the sum. The analogous rule holds for entries in the transposed positions.

Thus the masses $2|X_{ij}|^2$ on unordered pairs of different indices
move by the following rule. A pair occupying the selected edge is
killed. If just one index belongs to the edge, resample it uniformly
from the two endpoints. All other pairs stay fixed. Within a matching
one may perform the disjoint updates in any order. Until killing, each
index then moves independently within its block conditional on the
matching. Two indices in the same block are killed before the move.
Unmatched vertices can be treated as singleton blocks. For a phase
update on a singleton the off-diagonal masses are unchanged.

These rules are linear in the expected masses. In particular the
expected squared norm of the off-diagonal part is bounded by its
initial squared norm times the maximum survival probability. The
diagonal part evolves separately. In $\U(n)$ a touched diagonal entry
is deleted. In $\SU(n)$ the two imaginary entries are averaged, and
in $\SO(n)$ the diagonal vanishes.

\subsection{The resistance bound}

Let $L$ be the graph Laplacian with edge weights $w_e$,
$G=L^+$ its inverse on the orthogonal complement of the constants
and zero on constants. Write
$$
R_{xy}=G_{xx}+G_{yy}-2G_{xy},\quad
\res=\max_{x,y}R_{xy},\quad H=n\res .
$$
By Cauchy's inequality on the mean-zero subspace,
$R_{xy}$ is the supremum of $|u_x-u_y|^2/\ip{Lu}{u}$ over
nonconstant $u$. In particular $R_{xy}\ge1/\deg_w(x)$ for $y\ne x$.
Since $G$ is positive semidefinite with zero row sums,
$G_{xx}\le n^{-1}\sum_y R_{xy}\le\res$ and $|G_{xy}|\le\res$.

\begin{proposition}\label{prop:res}
For $t$ independent edge updates with all edges marked,
\begin{equation}\label{eq:contraction}
\E\|C_t v\|^2\le C e^{-ct/H}\|v\|^2 .
\end{equation}
Here and below $c,C$ stand for positive absolute constants which may
change from line to line.
\end{proposition}

\begin{proof}
Label the two indices. On selecting the edge joining them, send both
to a single uniformly chosen endpoint and stop. At distinct positions
the transition operator on functions of both positions, including their
values on the diagonal, is
$$
I-\tfrac12(L_x+L_y).
$$
Indeed, on the connecting edge the two possible moves send the pair
to the two diagonal states with equal probabilities. On all other
edges at most one particle moves. This identity uses only one edge
choice per step.

This meeting-time calculation is related to the hitting-time
potential of Aldous and Fill \cite[Proposition~14.5]{AF}.
As $LG=GL=I-\mathbf1\mathbf1^*/n$, the conditional increment of
$G_{xy}$ before stopping has expectation $1/n$. If $\tau$ is the killing time and $(X_j,Y_j)$ is the stopped pair started
at $(x,y)$, summation of the conditional increments up to step $k$ gives
$$
\frac1n\E(\tau\wedge k)
=\E G_{X_{\tau\wedge k},Y_{\tau\wedge k}}-G_{xy}\le2\res .
$$
Monotone convergence yields $\E\tau\le2H$, uniformly in the starting pair.

Markov's inequality in successive intervals of $\lceil4H\rceil$ steps
gives a survival probability at most $C e^{-ct/H}$.

In $\SU(n)$ write the diagonal as $i u$ where $\sum u_j=0$.
The expected loss of squared norm in one step is
$\ip{Lu}{u}/2$, while
$$
\|u\|^2=\frac1n\sum_{i<j}|u_i-u_j|^2\le \frac H2\ip{Lu}{u}.
$$
In $\U(n)$ each vertex is touched with probability at least $1/\res$.
The required diagonal bound follows in both cases.
\end{proof}

With uniform edge probabilities and $m$ edges we have
$\res\le m\,\mathrm{diam}_{\rm graph}$ by Cauchy's inequality along
a shortest path. Thus $H\ll n^3$ on cycles and paths and $H\ll n^4$
on all connected simple graphs. Lemma~\ref{lem:couple} now gives the
serial Wasserstein upper bounds.

\subsection{Alternating matchings}

For the path label each block $\{j,j+1\}$ by $j$, and singleton
endpoints by $0$ or $n$. The labels in a layer have the same parity.
From one layer to the next the labels of the two occupied blocks jump
independently by $\pm1$ with equal probabilities, with deterministic
reflection at the endpoints, until they coincide. Distinct labels
cannot reverse their order without meeting. If their distance is $D>0$,
the increment has nonpositive mean and second moment at least one.
When both labels are endpoints the increment is $-2$. Hence
$D(2n-D)$ has expected decrease at least one until meeting.
Indeed, if the distance changes by $a$, the change in this function is
$2(n-D)a-a^2$. Its conditional expectation is at most $-1$. Stopping at
the first meeting or at a deterministic time and using $0\le D(2n-D)\le n^2$
bounds the expected meeting time by $n^2$ layers.
On an even cycle take the directed distance, with both $0,n$ absorbing.
The increment has mean zero and second moment two. Use $D(n-D)$
instead. A meeting causes deletion in the layer with the common block.
This gives exponential survival bounds as above, on the scale $n^2$.

In $\U(n)$ the diagonal disappears in at most two layers.
In $\SU(n)$ let $P_1,P_2$ be the two averaging projections on the
diagonal. For a mean-zero $u$ let $a=\|(I-P_1)u\|$ and
$b=\|(I-P_2)P_1u\|$. The loss in a period is $a^2+b^2$, and
$$
\tfrac12\sum_{j<n}|u_j-u_{j+1}|^2
\le a^2+(a+b)^2\le3(a^2+b^2).
$$
A telescoping sum and Cauchy's inequality bound $\|u\|^2$ by $n^2$
times the sum on the left up to an absolute constant.
Thus \eqref{eq:contraction} holds for the product through $t$ periods,
with $H=n^2$. This proves the remaining Wasserstein upper bounds.

\section{Total variation from a product of projections}
\label{sec:tv}

\subsection{Endpoint covariance}

We return to the conditional setting of Lemma~\ref{lem:couple}.
Write $U_j=g_j\cdots g_1$, $U_0=I$ and $A_j=\Ad(U_j)$.
Let $J$ be the differential of the endpoint $U_M$ in the marked
variables, with velocities $g_j Z$ at the inputs and the output velocity
identified by $U_M^{-1}\dot U_M$. For an orthonormal basis of each
marked Lie algebra, its columns are $A_{j-1}^{-1}Z$. Consequently
\begin{equation}\label{eq:gram}
\graph=JJ^*=\sum_{j=1}^M Q_j,\quad Q_j=A_{j-1}^{-1}P_j A_{j-1},
\quad A_M^{-1} C_M=(I-Q_M)\cdots(I-Q_1).
\end{equation}

\begin{lemma}\label{lem:gram}
If $\|C_M\|_{\op}\le1/2$, then $\graph\ge I/4$.
\end{lemma}

\begin{proof}
For a unit vector $v$ set $v_0=v$ and $v_j=(I-Q_j)v_{j-1}$.
By orthogonality and Cauchy's inequality,
$$
1-\ip{v}{v_M}
=\sum_j\ip{Q_j v}{Q_j v_{j-1}}
\le \ip{\graph v}{v}^{1/2}(1-\|v_M\|^2)^{1/2}.
$$
The left side is at least $1/2$ by \eqref{eq:gram}.
\end{proof}

\subsection{Integration by parts on the marked variables}

Let $q$ be the number of marked updates. We allow both $q$ and the
schedule to be random. Each marked subgroup has dimension at most four.

\begin{proposition}\label{prop:tv}
For the endpoint $U_M$ of any such schedule,
\begin{equation}\label{eq:tv}
d_{\TV}(\mathcal L(U_M x),\mathcal L(U_M y))
\ll \E\|C_M\|_{\HS}^2+\E[q(n^2+q)]\,d_G(x,y).
\end{equation}
The implicit constant is independent of the number of unmarked updates.
\end{proposition}

\begin{proof}
Condition first on the schedule, the marks and the unmarked matrices.
Use a smooth $\psi:[0,\infty)\to[0,1]$ equal to one on $[0,1/8]$
and zero on $[1/4,\infty)$. Let $\omega=\psi(\|C_M\|_{\HS}^2)$.
The discarded mass is at most $8\E( \|C_M\|_{\HS}^2)$ with the conditional
expectation. On the support of $\omega$, Lemma~\ref{lem:gram} gives
$\|\graph^{-1}\|_{\op}\le4$.

For a unit $v\in V$ use the left-invariant input frames to define the
vector field with coefficients
$$
Z_v=\omega J^*\graph^{-1}v.
$$
Lemma~\ref{lem:gram} confines the support of $\omega$ to
$\{\lambda_{\min}(\graph)\ge1/4\}$. Thus the field extends smoothly by
zero on a neighborhood of the singular locus. On the invertible set the
identity $JZ_v=\omega v$ realizes the desired endpoint velocity.
For smooth $f$ the chain rule and integration by parts on the product
of the marked subgroups give
\begin{equation}\label{eq:parts}
\E\left[\omega\,\frac{d}{ds}\big|_{s=0} f(U_M\exp(sv))\right]
=\E Z_v(f\circ U_M)=-\E[f(U_M)\operatorname{div} Z_v].
\end{equation}
The frame fields are divergence free. In any unit frame direction,
the derivative of one adjoint action has operator norm at most two
by the commutator inequality. In the product for $C_M$ only one
factor is differentiated and all others are contractions. Therefore
$\|\partial C_M\|_{\op}\le2$ and $|\partial\omega|\ll n^2$ since
$\dim V\le n^2$. Each column of $J$ has norm one and derivative of
norm at most two. There are at most $4q$ columns, giving
$\|\partial\graph\|_{\op}\ll q$. Differentiating the inverse on
the support of the cutoff now bounds each coefficient derivative by
$C(n^2+q)$. In particular
$$
|\operatorname{div} Z_v|\ll q(n^2+q).
$$

Apply \eqref{eq:parts} to $f(\cdot\,x(s))$ along a minimizing geodesic
$x(s)$ from $x$ to $y$, using the direction of $\dot x(s)x(s)^{-1}$
and multiplying by the speed. Integrate, restore the discarded mass
and remove the conditioning. Smooth functions with uniform norm at
most one suffice to estimate variation by regularity of finite measures
on a compact manifold. This proves \eqref{eq:tv}.
\end{proof}

The cutoff and the use of a right inverse in this argument are closely
related to \cite[Section~10.2]{Jiang}. Here the cutoff uses the contraction
in \eqref{eq:cprod} itself. We do not require absolute continuity of
the whole endpoint law.

\subsection{A bound without a logarithm of the resistance}

We explain how to limit the cost in \eqref{eq:tv} for arbitrarily small
positive edge probabilities. On $V\otimes V$ let
$$
K_e=\E_{\rm Haar}\left[(\Ad(g_e)(I-P_e))^{\otimes2}\right],
\quad K_e^0=\E_{\rm Haar}\left[(\Ad(g_e))^{\otimes2}\right],
$$
where $P_e$ is projection onto the local Lie algebra. These are orthogonal
projections. Indeed $K_e^0$ is Haar averaging in a unitary representation
and $P_e$ commutes with the adjoint action of the local group.

For any positive edge probabilities $w$ we have
\begin{equation}\label{eq:tensor}
I-\sum_e w_e K_e\ \ge\ \frac c{n\res}I .
\end{equation}
To see this, let $K=\sum_e w_e K_e$. By independence,
$K^t=\E C_t^{\otimes2}$. For a simple tensor $u\otimes v$, Cauchy's
inequality and \eqref{eq:contraction} give
$\|K^t(u\otimes v)\|\le C e^{-ct/H}\|u\|\|v\|$.
For an orthonormal basis $(v_i)$ of $V$, expanding a unit tensor
$\sum_{ij}a_{ij}v_i\otimes v_j$ costs at most
$\sum_{ij}|a_{ij}|\le\dim V$. This factor is independent of $t$.
Taking $t$th roots and using positivity gives
$\|K\|\le e^{-c/H}$, which proves \eqref{eq:tensor} since $H\ge1$.

Let $m$ be the number of edges after merging parallel edges, and set
$$
w'_e=\min(w_e,m/\res),\quad s=\sum_e w'_e.
$$
With these conductances before renormalization, the maximum resistance
$\res'$ is at most $2\res$. Indeed the unit electrical flow between
two vertices minimizes $\sum_e i_e^2/w_e$ among unit flows, with minimum
their resistance. To recall why, the potential $G(e_x-e_y)$ gives that
flow and its energy. Its energy inner product with every divergence-free
flow is zero by summation by parts. Each current has absolute value
at most one, by cutting at a potential level strictly between its endpoint
values. All currents across the cut have the same direction and sum to
one. On a clipped edge the increase in the cost of this same flow is
$i_e^2(1/w'_e-1/w_e)\le\res/m$, and on every other edge it is zero.
Summing proves $\res'\le2\res$.

After selecting edge $e$, mark its update independently with probability
$w'_e/w_e$. All updates still use Haar matrices. The one-step second
moment operator is
$$
M_0=\sum_e (w'_e K_e+(w_e-w'_e)K_e^0).
$$
It is positive semidefinite. Apply \eqref{eq:tensor} to $w'/s$,
whose maximum resistance is $s\res'$. We get
$$
I-M_0\ge\sum_e w'_e(I-K_e)\ge\frac{c}{n\res'}I\ge\frac{c}{2H}I .
$$
Writing $\iota=\sum_i v_i\otimes v_i$ for an orthonormal basis of $V$,
we deduce
\begin{equation}\label{eq:mark}
\E\|C_t\|_{\HS}^2=\ip{\iota}{M_0^t\iota}
\le n^2 e^{-ct/(2H)} .
\end{equation}
At time $t=\lceil A H\log(n/\epsilon)\rceil$ the mark count is binomial
with mean $ts\le A n m^2\log(n/\epsilon)+1$ and second moment at most
$ts+(ts)^2$. These bounds use $s\le m^2/\res$ and incur no cost
depending on the smallest edge weight.

\subsection{Completion of the upper bounds for Haar updates}

For the first $t$ updates use the coupling with all updates marked,
from an arbitrary point and a Haar point. The expected Riemannian
distance is at most $C\sqrt n e^{-ct/H}$, with a possible change of $c$.
Use an independent second block of $t$ updates with the thinning just
described. By convexity, \eqref{eq:tv} integrated against the coupling
bounds the resulting total variation by
$$
Cn^2e^{-ct/H}
+C(n^2 ts+ts+(ts)^2)\sqrt n e^{-ct/H}.
$$
Let $L_*=\log(n/\epsilon)$. Since $m\le n(n-1)/2$, we have
$ts\le A n^5 L_*+1$. For $A\ge1$ the last display is bounded by
$C A^2 n^{11}L_*^2 e^{-c A L_*}$. Taking $A$ large enough gives a bound
of $\epsilon$ simultaneously for all $n\ge8$ and $0<\epsilon\le1/4$.
In particular no logarithm of the resistance enters the time estimate. The same argument for alternating matchings needs
no thinning. Use $H=n^2$ and $t$ periods in each block.
There are at most $2nt$ updates per block even with endpoint phases.
The Hilbert--Schmidt bound follows by summing the second moment
inequality over an orthonormal basis. This proves the total variation
upper bounds of Theorems~\ref{thm:main} and~\ref{thm:graph}.

\section{Lower bounds from the diagonal}\label{sec:lower}

\subsection{One random edge}

Let $u$ be a real unit eigenvector of the graph Laplacian with eigenvalue
$\lambda>0$, let $D=\operatorname{diag}(u)$ and let $Z(X)$ be the vector of
diagonal entries of $XDX^*$. Define $f(X)=\ip{u}{Z(X)}$.
Then $f(I)=1$, its Haar mean is zero, $|f|\le1$ and
$$
|f(X)-f(Y)|\le 2\|u\|_\infty\|X-Y\|_F .
$$
The mean follows since the Haar mean of $XDX^*$ is scalar with trace
zero. The Lipschitz estimate follows by differencing the two factors
and using $\|D\|_F=1$ and $\|D\|_{\op}=\|u\|_\infty$.

Conditional on the current matrix and the chosen pair, the
expected values of the two new diagonal entries are both the average
of the two old entries. For the real group this uses symmetry of $XDX^*$.
Thus $Tf=(1-\lambda/2)f$. Only the two selected entries change,
their sum stays fixed and their absolute values are bounded by
$\|u\|_\infty$. The change in $f$ on edge $ij$ is at most
$2\|u\|_\infty |u_i-u_j|$. Hence the one-step conditional variance
is at most $4\lambda\|u\|_\infty^2$. With $b=1-\lambda/2$ the variance
at time $t+1$ is at most $b^2$ times that at time $t$ plus this last
bound. Since $0<\lambda\le2$, the variance starting from the identity
or under Haar is at most $8\|u\|_\infty^2$.

Writing $W_1(t)$ and $d_{\TV}(t)$ for the distances from the walk
started at the identity to Haar, we obtain for $b>0$
\begin{equation}\label{eq:wilson}
W_1(t)\ge\frac{b^t}{2\|u\|_\infty},\quad
d_{\TV}(t)\ge\max\left\{b^t/2,\
1-64\|u\|_\infty^2 b^{-2t}\right\}.
\end{equation}
The last bound follows by testing the event $f>b^t/2$ and using
Chebyshev's inequality for both laws.

For the path use $u_j=\sqrt{2/n}\cos(\pi(j-1/2)/n)$, and for the
cycle take $u_j=\sqrt{2/n}\cos(2\pi j/n)$. The corresponding
eigenvalues are $2(1-\cos(\pi/n))/(n-1)$ and
$2(1-\cos(2\pi/n))/n$. Both are of order $n^{-3}$.
For total variation the first bound in the maximum gives the
$\log(1/\epsilon)$ term, and the second gives the $\log n$ term
for large $n$. More explicitly, $d_{\TV}(t)\le\epsilon$ implies
$b^t\le2\epsilon$ and $b^{2t}\le64\|u\|_\infty^2/(1-\epsilon)$.
Since $-\log b\sim n^{-3}$, the two inequalities together imply
$t\gg n^3\log(n/\epsilon)$ for large $n$. The first inequality alone
covers bounded $n$ after decreasing the constant. For normalized Wasserstein distance
$\overline W_1(t)\ge b^t/(2\sqrt2)$. This proves the serial
lower bounds of Theorem~\ref{thm:main} since $W_2\ge W_1$.

For the worst simple graph take two cliques of size $\lfloor n/3\rfloor$,
join one chosen vertex in each by a path through all remaining vertices
and use uniform edge probabilities. Testing $L$ on a vector constant
$1$ and $-1$ on the two cliques and linear on the path shows that
its first positive eigenvalue is $O(n^{-4})$. The resistance bound
gives the matching lower bound. For a corresponding unit eigenvector
$\max_{i,j}|u_i-u_j|^2\le \res\lambda\ll n^{-1}$, so
$\|u\|_\infty\ll n^{-1/2}$ by the zero mean. Equation~\eqref{eq:wilson}
proves the lower bound in Theorem~\ref{thm:graph}.

\subsection{Two alternating layers}

At layer $b$ assign to both sites of each block labeled $j$ the value
$\sqrt{2/n}\cos(j\theta)$, with the same convention for a singleton.
Here $\theta=\pi/n$ on the path and $2\pi/n$ on the even cycle.
Write $u_b$ for the resulting vector and $P_b$ for averaging within
these blocks. These vectors have zero mean and norm one. On the path,
reflection of the labels about $0$ and $n$ identifies their sums with
sums on a cycle of length $2n$ over one parity class, counting an
interior label twice and each included endpoint once.
On the cycle use the $n/2$ equally spaced labels, each repeated twice.
The cosine addition formula gives
$P_b u_{b+1}=(\cos\theta)u_b$, with reflection at endpoints.

Take $D=\operatorname{diag}(u_1)$ and after $b$ layers use
$f_b(X_b)=\ip{u_{b+1}}{Z(X_b)}$. Its initial value is one at the
identity and its conditional mean is $(\cos\theta) f_{b-1}(X_{b-1})$.
The conditional variance is bounded by
$$
4\|u_1\|_\infty^2
\sum_{ij\text{ updated in layer }b}|(u_{b+1})_i-(u_{b+1})_j|^2
\ll n^{-3},
$$
since the blocks are independent and each difference is $O(n^{-3/2})$.
The variance from the identity is thus $O(1/n)$.
The same holds under Haar by iterating from Haar over an even number
of layers and using periodicity of the statistics.
The proof of \eqref{eq:wilson} applies with mean $(\cos\theta)^{2t}$
at $t$ periods. This proves Theorem~\ref{thm:main}(ii).

\section{Fixed local laws on the special unitary group}
\label{sec:spread}

\subsection{A slowly decaying mode without reversibility}

We prove the lower bound in Theorem~\ref{thm:gates}(i).
On the complex Hilbert space of all $n$ by $n$ matrices with
Hilbert--Schmidt inner product let
$$
A X=\sum_e\int(X-g_e^*Xg_e)\,d\eta(g),
$$
where $g_e$ denotes the oriented embedding. Write $X_{\rm off}$ for
the off-diagonal part. There is a constant $c_\eta>0$ such that
\begin{equation}\label{eq:coercive}
\Rea\ip{AX}{X}\ge c_\eta\left(\|X_{\rm off}\|_F^2+
\sum_j |X_{j+1,j+1}-X_{jj}|^2\right).
\end{equation}
Indeed the real part for each edge is half the mean squared displacement.
On that edge the nontrivial parts are the traceless two by two block,
and the columns and rows joining the pair to the remaining coordinates.
They carry copies of three fixed representations without invariant vectors.
The displacement form has a positive minimum on each of their unit
spheres by dense generation. Summing over edges gives \eqref{eq:coercive}.

Let $\theta=2\pi/n$ and $D=\operatorname{diag}(e^{ij\theta})_{j=1}^n$.
The operator $A$ commutes with simultaneous cyclic shifts of the row
and column indices. In the frequency space containing $D$, the diagonal
part has dimension one. In the decomposition into the unit vector
$D/\sqrt n$ and its orthogonal complement write
$$
A=\begin{pmatrix} a&b\\c&Q\end{pmatrix}.
$$
We have $\Rea Q\ge c_\eta I$ by \eqref{eq:coercive}.
A single edge term of $AD$ or $A^*D$ is supported on its two by two
block and has norm $O(\theta)$, because the diagonal entries of $D$
there differ by $O(\theta)$. Each entry lies in at most two blocks.
Hence $\|b\|+\|c\|\ll\theta$. Pairing the same edge term with $D$
uses only the traceless part of that block of $D$, so $|a|\ll\theta^2$.

For $|z|<c_\eta/2$ the inverse of $Q-z$ has norm at most $2/c_\eta$.
Consequently the map $z\mapsto a-b(Q-z)^{-1}c$ carries
$|z|\le C_\eta\theta^2$ into itself and has Lipschitz constant
$O_\eta(\theta^2)$ by the resolvent identity. First choose $C_\eta$
large enough, then take $n$ large. For this fixed point $z$ set $E=-\sqrt n(Q-z)^{-1}c$ in the
complement. Then the two block equations are
$$
a\sqrt n+bE=z\sqrt n,\quad c\sqrt n+QE=zE .
$$
Thus $X=D+E$ is an eigenvector of $A$, $E$ is off-diagonal and
$\|E\|_F\ll_\eta\sqrt n\,\theta$. All row norms of $E$ are equal
by the choice of frequency, as are all column norms. They are
$O_\eta(\theta)$. By \eqref{eq:coercive},
$\Rea z\gg_\eta\theta^2$. It follows that
$$
\lambda=1-z/n,\quad 1-|\lambda|^2\sim_\eta n^{-3}.
$$

The statistic $f(U)=\Tr(X U D^* U^*)$ satisfies $Tf=\lambda f$,
$f(I)=n$ and $\int f\,dm_n=0$. Also
$\|f\|_\infty\le n(1+O_\eta(\theta^2))$ and its Lipschitz constant
is at most $2\|X\|_F$. In a single update the change has absolute
value at most the trace norm of $g_e^*Xg_e-X$. This matrix is supported
on the two rows and columns meeting the edge, has rank at most four
and Frobenius norm $O_\eta(\theta)$ by the row and column bounds and
the estimate for $D$. Thus the one-step conditional variance is
$O_\eta(n^{-2})$. Iteration gives variance $O_\eta(n)$ both from the
identity and under Haar, using squared moduli for complex variables.
At time $t$ project onto the direction of $\lambda^t$ and divide by
$n$. The mean from the identity is $|\lambda|^t$, the variance is
$O_\eta(1/n)$, the uniform bound is at most $1+O_\eta(\theta^2)$ and
the Lipschitz constant is $O_\eta(1/\sqrt n)$. The argument of
\eqref{eq:wilson} gives all three lower bounds.

The same eigenvector gives the sharpness statement for
\eqref{eq:restricted}. Conjugation on traceless complex matrices is
irreducible since an invariant subspace is an ideal in
$\mathfrak{sl}_n(\C)$ by differentiation and complexification.
Schur orthogonality gives
$\|f\|_2=\|X\|_F\|D\|_F/\sqrt{n^2-1}\sim_\eta 1$.
Thus the normalized function has Lipschitz constant $O_\eta(\sqrt n)$
and its norm loss is of order $n^{-3}$.

\subsection{Isolated updates and spread-out laws}

Suppose $\eta$ is spread out. There are a fixed integer $k$ and
$\alpha>0$ such that $\eta^{*k}\ge\alpha m_2$. To verify this, truncate
a nonzero density in a convolution power to obtain a nonzero bounded
subdensity. Its self-convolution is continuous by translation continuity
in $L^2$ and positive on an open ball. A power of this ball contains
a neighborhood of the identity, since powers of its center come
arbitrarily close to the identity by compactness and the metric is
bi-invariant. A power of this neighborhood covers the group by
connectedness and compactness. Convolution of continuous nonnegative
functions is positive on the product of their positivity sets.
The resulting continuous subdensity therefore has positive minimum.

In a block of $n$ successive edge choices call an edge isolated if it
occurs exactly $k$ times and neither neighbor occurs. Its probability
of isolation is
$$
\binom nk n^{-k}(1-3/n)^{n-k},
$$
bounded away from zero for all sufficiently large $n$.
Isolated edges form a matching, disjoint also from every remaining
update in the block. We may therefore replace the $k$ updates of each
isolated edge by their product and mark the Haar part of this product
with probability $\alpha$, independently across the isolated edges.
All other matrices are unmarked. This preserves the law at block
endpoints. The random matching $M$ of marked edges satisfies
$\PP(e\in M)\ge c_\eta$ for every edge.

For a matching the projections $K_e$ of Section~\ref{sec:tv} commute and
\begin{equation}\label{eq:matching}
I-\prod_{e\in M}K_e\ge\tfrac14\sum_{e\in M}(I-K_e).
\end{equation}
To see the factor four, complexify $V$ and extend to all matrices by
letting the local projection $P_e$ still remove the traceless part
of its two by two block. A tensor of two matrix units has at most
four indices. Among any five disjoint edges one misses them all.
Its $I-K_e$ annihilates this tensor, and it commutes with the other
four factors. Hence any such product of five defects is zero.
Simultaneous diagonalization proves \eqref{eq:matching}, which we
then restrict to the original space.

Conditional on the matching, the schedule and the unmarked matrices,
the expected tensor square of the corrected product is a unitary
times $\prod_{e\in M}K_e$. Let $S$ be the unconditional expectation.
For every tensor $v$, Jensen's inequality gives
$$
\begin{aligned}
\|S v\|^2&\le\E\left\|\prod_{e\in M}K_e v\right\|^2\\
&\le\|v\|^2-c_\eta\sum_e\ip{(I-K_e)v}{v}
\le (1-c'_\eta/n^2)\|v\|^2 .
\end{aligned}
$$
Indeed, \eqref{eq:tensor} with $w_e=1/n$ and $\res\ll n^2$ gives
$\sum_e(I-K_e)\ge c n^{-2}I$. In applying \eqref{eq:matching} only
the individual inclusion probabilities of the edges are needed.
Over $b$ independent blocks the second moment operator is $S^b$.
Pairing with $\iota$ gives
$\E\|C\|_{\HS}^2\le n^2\exp(-c_\eta b/n^2)$ for the corrected product
$C$. This bounds the contraction factor squared in
Lemma~\ref{lem:couple} as well. Taking two stages of
$\lceil C_\eta n^2\log(n/\epsilon)\rceil$ blocks each, with at most
$n$ updates per block, Proposition~\ref{prop:tv} gives the upper
bound of Theorem~\ref{thm:gates}(i). The polynomial prefactor $n^2$
is absorbed in the time chosen.

\section{Estimates under dense generation alone}\label{sec:entropy}

\subsection{Comparison on two disjoint edges}

Let $S$ denote the one-step operator on densities with respect to $m_n$,
so $S u(x)=\E u(g^{-1}x)$. For any pair $ij$ let $P_{ij}$ now denote
Haar averaging over the left action of its $\SU(2)$, and write
$$
\dir_{ij}(u)=\|u-P_{ij}u\|_2^2,\quad
D(u)=\|u\|_2^2-\|S u\|_2^2.
$$
For two disjoint cycle edges $e,e'$ let $S_{e,e'}$ use just these
edges with probability $1/2$ each. Its local measure on
$\SU(2)\times\SU(2)$ is
$\nu=(\eta\otimes\delta_I+\delta_I\otimes\eta)/2$.

The support of $\check\nu*\nu$ generates a dense subgroup, where
$\check\nu$ denotes the image under inversion. In fact the closed
generated subgroup projects onto both factors, by the products
$(g^{-1},h)$ for $g,h\in\operatorname{supp}\eta$. Its intersection
with the first factor is a closed normal subgroup of that factor
and contains all $g^{-1}g'$ with $g,g'\in\operatorname{supp}\eta$.
If contained in the center, the support of $\eta$ would lie in a
single central coset and generate an abelian subgroup. Every proper
closed normal subgroup is central by simplicity of the Lie algebra
and connectedness. This proves containment of the whole first factor
and likewise of the second.

By Varj\'u \cite[Corollary~7 and Theorem~6]{Var}, on this fixed product
group a mean-zero function of $L^2$ norm one and Lipschitz constant
$B$ loses at least $c_\eta\log^{-2}(2+B)$ in squared norm under the
average. The possible inclusion of the uniform norm in the Lipschitz
norm changes only a constant, by the fixed diameter and zero mean.
Here the connected group $\SU(2)\times\SU(2)$ is semisimple and
independent of $n$. Corollary~7 applies to $\nu$ by the density of the
subgroup generated by the support of $\check\nu*\nu$. Theorem~6 allows
the exponent two. The same verification applies with $\eta$ replaced
by $\check\eta$, because inversion preserves dense generation.

For a real function $u$ of global Lipschitz constant $B$,
restrict to each orbit of the pair of edges, with the normalized
Haar measure of the product. If the standard deviation is at least
$\tau$, apply the estimate after centering and dividing by that
standard deviation. The local Lipschitz constant after normalization
is at most $B/\tau$, since the orbit map is length preserving on
tangent vectors. Otherwise charge $\tau^2$ for the variance.
The Haar variance on the orbit dominates the average of the two
single-edge variances. Integrating and averaging over unordered
disjoint pairs, each edge occurs with the same frequency and the
average of $S_{e,e'}$ is $S$. By convexity of the squared norm,
\begin{equation}\label{eq:varju}
\frac1n\sum_{e}\dir_e(u)
\le C_\eta\log^2(2+B/\tau)D(u)+\tau^2 .
\end{equation}
The sum is over cycle edges only. The same bound with $2\tau^2$
holds for complex functions by taking real and imaginary parts.

For the Haar cycle $P=n^{-1}\sum_e P_e$, the coupling in Section~2 gives
$\|P^t u\|_\infty\ll \sqrt n B e^{-ct/n^3}$ on mean-zero Lipschitz
functions. Since $P$ is positive semidefinite and selfadjoint, the
spectral theorem gives spectrum in $[0,e^{-c/n^3}]$ on the mean-zero
subspace. Indeed the estimate excludes spectral mass above this
interval for each such function and these functions are dense.
Consequently the left side of \eqref{eq:varju} is at least $c n^{-3}$
for normalized mean-zero functions. Take $2\tau^2=c n^{-3}/2$ and
apply the comparison to the inverse local law to estimate $T$.
Since $B\sqrt n\gg1$ by the diameter bound and normalization,
$\log(2+n^{3/2}B)\ll\log(2+nB)$. This proves \eqref{eq:restricted}.

\subsection{Entropy and adjacent comparisons}

Let $f$ be a positive density with $\Lip(\log f)\le K$, $K\ge2$.
Write $\Ent(f)=\int f\log f\,dm_n$. We use
\begin{equation}\label{eq:ent}
\Ent(f)\le\sum_{i<j}\left(\Ent(f)-\Ent(P_{ij} f)\right).
\end{equation}
This is a special case of the entropy inequalities in \cite{BCEM}.
Here is the heat flow argument in our setting.
For a positive smooth density $v$ write
$I(v)=\int \|\nabla v\|^2/v\,dm_n$, identifying tangent vectors by
right translation. Write $\Pi_{ij}$ for projection onto the local Lie
algebra. The gradient of $P_{ij}v$ has zero component along this algebra.
The adjoint action of the local group preserves its orthogonal complement.
Differentiating the average and using weighted Cauchy gives
$$
I(P_{ij}v)\le\int\|(I-\Pi_{ij})\nabla v\|^2/v\,dm_n .
$$
The projections sum to the identity on the off-diagonal subspace and
to $n/2$ times the identity on the traceless diagonal. Hence
$\sum_{i<j}(I(v)-I(P_{ij}v))\ge I(v)$.
Along the heat flow of the bi-invariant Laplacian the entropy decreases
at rate $I(v)$ by integration by parts. The flow commutes with the
averages and converges to one since the group is compact and connected.
Integrating gives \eqref{eq:ent}, with general positive continuous
densities obtained by first flowing for a positive time and then
letting this time decrease to zero.

On a single orbit divide $f$ by its orbit mean and call the resulting
density $v$. Then $\|v\|_\infty\ll(1+K)^3$ by integrating in a ball
of radius $(1+K)^{-1}$ at a maximum on $\SU(2)$.
The inequalities
$$
x\log x-x+1\ll(1+\log^+x)(\sqrt x-1)^2,\quad
\int(\sqrt v-1)^2\le2\Var(\sqrt v)
$$
follow by separating $x\le2$ and $x>2$ in the first, and by
$\int v=1$ in the second. Restoring the means gives
$\Ent(f)-\Ent(P_{ij}f)\ll\log(2+K)\dir_{ij}(\sqrt f)$.

Every gate on $ij$ is a product of at most $2n$ adjacent gates, using
each edge at most twice. Move one coordinate next to the other by
signed swaps of determinant one, act there and undo the swaps.
The displacement of $u$ by any fixed gate on $e$ has $L^2$ norm
at most $2\sqrt{\dir_e(u)}$, by subtracting $P_e u$.
Telescoping the product of translations, using Cauchy's inequality
and integrating gives
$\dir_{ij}(u)\ll n\sum_{e}\dir_e(u)$ over cycle edges.
Summing over the pairs gives
\begin{equation}\label{eq:entadj}
\Ent(f)\ll n^3\log(2+K)\sum_{e}\dir_e(\sqrt f).
\end{equation}

\subsection{Entropy production and smoothing}

On each orbit of two disjoint edges, normalize $f$ to a density
$v$ as above. In dimension six the same ball argument gives
$\|\sqrt v\|_\infty\ll(1+K)^3$ and
$\Lip(\sqrt v)\ll(1+K)^4$. Repeat the proof of \eqref{eq:varju}
with $\sqrt v$ on each orbit. The orbit means of $f$ are unchanged
by the local averages, so restoring these means and integrating gives
$$
\frac1n\sum_e\dir_e(\sqrt f)
\le C_\eta\log^2((2+K)/\tau)D(\sqrt f)+\tau^2
\quad(0<\tau<1).
$$
For $a,b>0$ we have
$a\log(a/b)-a+b\ge(\sqrt a-\sqrt b)^2$.
Apply this with $a=f(g^{-1}x)$ and $b=Sf(x)$ and integrate over
$g,x$. The square loss can only decrease upon replacing $\sqrt{Sf(x)}$
by $S\sqrt f(x)$, the best constant in the $g$ variable. After integration the minimum square error equals
$$
\int (Sf-(S\sqrt f)^2)\,dm_n
=\|\sqrt f\|_2^2-\|S\sqrt f\|_2^2=D(\sqrt f).
$$
On the entropy side the linear terms cancel and the logarithmic terms
give $\Ent(f)-\Ent(Sf)$. This proves the required bound for $D(\sqrt f)$.
The Lipschitz bound on $\log f$ is preserved by $S$, since the same
ratio bound holds for each translated density. Combining the estimates,
\begin{equation}\label{eq:loss}
\Ent(f)\le C_\eta n^4\log(2+K)
\left(\log^2((2+K)/\tau)(\Ent(f)-\Ent(Sf))+\tau^2\right).
\end{equation}

Take $K=(A_\eta n/\epsilon)^6$ with $A_\eta$ sufficiently large and
initial density $f(x)$ proportional to $\exp(-K\|x-I\|_F)$.
A maximal $1/K$-separated subset in chord distance has cardinality
at most $(1+2K\sqrt n)^{2n^2}$ by Euclidean volume comparison.
The balls of radius $1/K$ cover the group and have equal Haar mass.
Thus $\Ent(f)\ll n^2\log K$, and the mass outside the ball of radius
$\epsilon/4$ is at most
$$
e^{1-K\epsilon/4}(1+2K\sqrt n)^{2n^2}.
$$
Using the diameter $2\sqrt n$ in chord distance shows that $f\,dm_n$
is within $\epsilon/2$ of the identity point mass in $W_2$.

Take $\tau=K^{-2}$ and fix a sufficiently small absolute $c_0>0$.
As long as the entropy exceeds $c_0\epsilon^4/n^2$, the term
$C_\eta n^4\log(2+K)\tau^2$ is at most half the entropy by our
choice of $A_\eta$. Thus \eqref{eq:loss} gives fractional decrease
at least $c_\eta n^{-4}\log^{-3}K$ per step. More precisely, until reaching the target, the entropy at time $j$
is bounded by
$$
C n^2\log K\,\exp\left(-\frac{c_\eta j}{n^4\log^3 K}\right).
$$
The logarithm of the ratio of the initial bound to the target is
$O_\eta(\log(n/\epsilon))$, as is $\log K$. Thus
$O_\eta(n^4\log^4(n/\epsilon))$ steps suffice.
Pinsker's inequality and $W_2^2\le4n\,d_{\TV}$ give distance at
most $\epsilon/2$ to Haar at that time. The initial smoothing error
cannot increase under common updates. Right translation transfers
the result to every starting point. This proves Theorem~\ref{thm:gates}.

\par\medskip
\Needspace{10\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}